\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\FQ}{\mathrm{FQ}}
\newcommand{\F}{\mathbb{F}}

\title[Connected domination in the folded $9$- and $10$-cube]{The connected domination numbers of the folded $9$-cube and the folded $10$-cube}
\author{Ryosuke Morita}
\address{Independent Researcher}
\email{rmorita.personal@gmail.com}
\urladdr{ORCID: \href{https://orcid.org/0009-0004-1984-8981}{0009-0004-1984-8981}}
\date{January 4, 2027}

\hypersetup{pdftitle={The connected domination numbers of the folded 9-cube and the folded 10-cube},pdfauthor={Ryosuke Morita}}

\begin{document}

\begin{abstract}
Let $a(n)$ be the least size of a connected dominating set of the folded $n$-cube (OEIS A404241).
We show by computer that $a(9)=40$ and $a(10)=72$. The upper bounds are due to Lyle; to our knowledge, the
lower bounds are new. For $n=9$ we exclude connected dominating sets with $39$ vertices by an exhaustive search. For
$n=10$ the graph is bipartite, and each half of a connected dominating set covers the whole other half. We
show that every half with $36$ vertices contains one of four sets with $32$ vertices or one of ten halves with $35$ vertices, or is one of
$7{,}481$ halves, up to symmetry. The possible halves with at most $35$ vertices follow
from this list, and a second computation shows that a half with $35$ and a half with $36$ vertices never form a
connected set. This is a computer-assisted proof. The arguments that justify the searches are written out,
and the main searches were done with two programs each, but nothing has been verified in a
proof assistant. Programs, lists and logs are available.
\end{abstract}

\maketitle

\section{Introduction}

The \emph{folded $n$-cube} $\FQ_n$ arises from the $n$-dimensional cube by identifying antipodal points. It has
$2^{n-1}$ vertices and, for $n\ge3$, is regular of degree $n$. A set $S$ of vertices of a graph is a \emph{connected dominating set} if
every vertex lies in $S$ or has a neighbour in $S$, and $S$ induces a connected subgraph. Let $a(n)$ be the least
size of a connected dominating set of $\FQ_n$.

This is the sequence A404241 of the OEIS~\cite{oeis}, which lists $a(2),\dots,a(8)=1,1,2,4,8,15,24$ and notes that
$a(9)\ge37$. Lyle~\cite{lyle1} found connected dominating sets that give $a(9)\le40$ and $a(10)\le72$, and stated the ranges
$37\le a(9)\le40$ and $64\le a(10)\le72$. Lyle~\cite{lyle2} also showed that $\FQ_{10}$ has no dominating cycle with $64$ vertices. The lower bound for $n=10$ was raised to $67$ in~\cite{morita}.

\begin{theorem}[computer-assisted]\label{thm:main}
We have $a(9)=40$ and $a(10)=72$.
\end{theorem}

The next value satisfies $118\le a(11)\le128$; the lower bound is from~\cite{morita}, and the upper bound follows from
the value $128$ for the connected domination number of the $10$-dimensional cube~\cite{lyle1}.

\subsection*{What is new and what is not}
The upper bounds are due to Lyle. The two sets printed below were found by our own heuristic search. That every vertex after the first two covers at most $n-2$
new vertices is well known for cubes~\cite{bhkl,dhm}, and the OEIS entry uses it for $\FQ_9$. For even $n$ we treat the two halves of a
bipartite graph separately. Dvo\v{r}\'ak, Havel and Mollard~\cite[proof of Theorem~1(ii)]{dhm} did this for the cube. Their
argument carries over to $\FQ_{10}$ and gives $a(10)\ge64$. What we add are the computations, and the
reduction of the case $n=10$ to a single list of halves with $36$ vertices.

We searched the OEIS, MathWorld, Lyle's repositories, zbMATH, Crossref, Zenodo and the web on January 3 and 4, 2027, and found no earlier
proof of $a(9)\ge38$ or $a(10)\ge68$. Such a search cannot rule one out.

\subsection*{How far the result depends on computers}
The lower bounds rest on searches of about $58$ CPU hours ($n=9$) and $8$ CPU hours ($n=10$), and on several shorter
computations. Statements that are established only by a program are called \emph{Computations} below. We prove the rules by which the
programs discard cases. That the programs implement these rules correctly was tested, but not proved
(Section~\ref{sec:trust}).

\section{Covering with few repetitions}\label{sec:cover}

Let $g_1,\dots,g_n$ span $\F_2^{n-1}$ with $g_1+\dots+g_n=0$ as their only linear relation. Then $\FQ_n$ is the graph on $\F_2^{n-1}$ in which $x$ and $y$
are adjacent if $x+y\in\{g_1,\dots,g_n\}$. Translations and permutations of the $g_i$ are automorphisms. We call two sets
\emph{equivalent} if such a map, or a product of them, takes one to the other.
We say that $x$ \emph{covers} its $n$ neighbours, and write $N(P)$ for the set of vertices covered by points of $P$. Let $n\ge5$. Then $\FQ_n$ has no
triangles. If $x+y=g_a+g_b$ with $a\ne b$, this representation is unique, so two vertices at distance two
have exactly two common neighbours, $x+g_a$ and $x+g_b$.

If $S$ is a connected dominating set with at least two vertices, then every vertex has a neighbour in $S$, that is, $N(S)$ is the
whole vertex set. Adding a vertex adjacent to $S$ gives another connected dominating set. So to prove
$a(n)\ge k+1$ it suffices to exclude the size $k$ (a single vertex does not dominate).

We use two kinds of connected sets.
\begin{enumerate}
\item[(I)] $n\ge5$ is arbitrary. Two vertices are \emph{linked} if they are adjacent.
\item[(II)] $n\ge6$ is even. Then $\FQ_n$ is bipartite; its two halves have $2^{n-2}$ vertices each and are exchanged by a
translation by any $g_i$. We consider subsets of one half, which cover vertices of the other half. Two vertices are \emph{linked} if they are at distance two.
\end{enumerate}
In both cases a set is called \emph{linked} if the graph of its linked pairs is connected. Call a linked set $P$ \emph{large enough} if it has at least two elements
in case (I), and at least one element in case (II).

\begin{lemma}\label{lem:two}
Let $C$ be a linked set that is large enough, and let $v\notin C$ be linked to a point of $C$. Then at least two
neighbours of $v$ belong to $N(C)$.
\end{lemma}
\begin{proof}
Case (II): if $v$ is at distance two from $p\in C$, the two common neighbours of $v$ and $p$ are in $N(C)$.
Case (I): let $v$ be adjacent to $p\in C$. As $C$ is linked with at least two points, $p$ has a neighbour $q\in C$. There are no
triangles, so $v$ and $q$ are at distance two. Their two common neighbours are in $N(C)$.
\end{proof}

For a linked set $P$ that is large enough put
\[
  \operatorname{loss}(P)=(n-2)|P|+c-|N(P)|,\qquad c=4\text{ in case (I)},\quad c=2\text{ in case (II)}.
\]
This is $0$ for two adjacent vertices in case (I) and for one vertex in case (II). By Lemma~\ref{lem:two} it does not decrease when a
linked point is added. Hence $\operatorname{loss}(P)\ge0$, and $\operatorname{loss}(P)\le\operatorname{loss}(T)$ whenever $P\subseteq T$ are linked and $P$
is large enough, because $T$ arises from $P$ by adding linked points one at a time.

\begin{lemma}[weight bound]\label{lem:weight}
Let $P\subseteq T$ be linked sets, $P$ large enough, such that $T$ covers all vertices (of the other half, in case (II)). Let $w\ge0$ be a
weight on the vertices to be covered that vanishes on $N(P)$. Let $s(v)$ be the sum of the $n-2$ largest of the weights of the $n$ neighbours of $v$. Then
\[
  \sum_uw(u)\ \le\sum_{v\in T\setminus P}s(v).
\]
\end{lemma}
\begin{proof}
Order $T\setminus P$ as $v_1,v_2,\dots$ so that each $v_i$ is linked to a point of $C_i=P\cup\{v_1,\dots,v_{i-1}\}$. Assign every $u\notin N(P)$ to the
first $v_i$ that covers it. By Lemma~\ref{lem:two} at least two neighbours of $v_i$ are in $N(C_i)$ and are not assigned to $v_i$. So the
weights assigned to $v_i$ have sum at most $s(v_i)$.
\end{proof}

In a search, suppose that $T$ must contain $P\cup Q$, that all its further points are in a set $A$, and that there are at most $r$ of them. Then
\begin{equation}\label{eq:bound}
  \sum_uw(u)\ \le\ \sum_{v\in Q}s(v)+\bigl(\text{the sum of the $r$ largest values of }s\text{ on }A\bigr).
\end{equation}
If this fails for some weight $w$, the branch is empty. If it would fail after the decision to include (exclude) a point $v\in A$, then
$v$ can be excluded (included). The programs look for good weights with a subgradient method in floating-point arithmetic, round them to
integers, and evaluate~\eqref{eq:bound} in integers only. So rounding errors can make the bound weaker, but not wrong.

\section{The folded $9$-cube}\label{sec:nine}

Let $T$ be a connected dominating set of $\FQ_9$ with $39$ vertices. In case (I) we have $\operatorname{loss}(T)=7\cdot39+4-256=21$. A \emph{window} is a
linked set of $12$ vertices. Since $T$ is connected, it contains windows, and all of them have loss at most $21$.

\begin{computation}\label{comp:windows}
Up to equivalence there are $762{,}211$ windows of loss at most $21$.
\end{computation}

By monotonicity of the loss, every such window arises from a linked set with $11$ elements and loss at most $21$ by adding a linked point, so the list is made
step by step. We order the windows by the triple consisting of the loss, a fixed invariant, and a canonical form, and search as follows for every window $W$ on the list. Start
with $P=W$, $Q=\emptyset$. A point that is chosen later is put into $Q$, and moves to $P$ as soon as it is linked to $P$. Choose a vertex $u$ that is not yet covered and has the fewest neighbours that can still be chosen, and branch on the
neighbour that covers it; a neighbour that was tried is excluded afterwards. If everything is covered but $Q\neq\emptyset$, branch on the points linked to
$P$. Use~\eqref{eq:bound} in every node. In addition, discard a branch as soon as $P$ contains a window that comes before $W$ in the order, and, while $P$ is small, exclude points that would create one.

No set is lost. Given $T$, let $W'$ be a window in $T$ that is minimal in the order, and let $W$ be the equivalent window on the list. Move $T$
so that $W'$ becomes $W$. Then the image of $T$ contains $W$ and contains no window that comes before $W$, so it is found from $W$.

\begin{computation}\label{comp:nine}
No window on the list extends to a connected dominating set of $\FQ_9$ with $39$ vertices.
\end{computation}

The search took $4{,}972{,}944{,}583$ nodes and $58.2$ CPU hours. Hence $a(9)\ge40$. The set
\begin{quote}\small\ttfamily\raggedright
01 03 07 14 1c 1d 21 2a 2e 2f 31 3a 40 41 44 4f 54 5a 5b 6d 6f 74 76 77 82 92 93 9c 9d a1 a4 a5 cb ce cf e8 f6 f7 f8 f9
\end{quote}
shows $a(9)\le40$. Here the vertices of $\FQ_9$ are the numbers $0,\dots,255$ in hexadecimal notation, read as vectors in $\F_2^8$, and the $g_i$ are
$1,2,4,\dots,128$ and $255$.

Before this search we had obtained the same result with another program, which extends partial sets level by level, removes equivalent and dominated ones up
to size $12$, and then finishes $1{,}865{,}304$ cases depth-first ($8.15\cdot10^9$ nodes, $126$ CPU hours). It also uses a weight bound of the type
of Lemma~\ref{lem:weight}, but not the order on windows.

\section{The folded $10$-cube: halves}\label{sec:halves}

From now on $n=10$. The two halves of $\FQ_{10}$ have $256$ vertices each. We identify each of them with $\F_2^8$, in such a way that $x$ in one half and $y$
in the other are adjacent if and only if $x+y\in\{0,e_1,\dots,e_8,\mathbf 1\}$, where $\mathbf 1=e_1+\dots+e_8$.

\begin{definition}
A \emph{side} is a linked set $T$ in one half (case (II)) that covers all $256$ vertices of the other half. A \emph{core} is a set of
$32$ vertices in one half that covers all $256$ vertices of the other half; it need not be linked.
\end{definition}

\begin{lemma}\label{lem:halves}
Let $S$ be a connected dominating set of $\FQ_{10}$ with at least two vertices. Then the part of $S$ in either half is a side.
\end{lemma}
\begin{proof}
Every vertex has a neighbour in $S$, and this neighbour is in the other half. A path in $S$ alternates between the halves, so its vertices in one
half form a sequence in which consecutive ones are at distance two or equal.
\end{proof}

If $T$ is a side with fewer than $256$ points, adding a linked point gives a side again. Let $T$ be a side with $K$ points. Its loss is $8K+2-256$, which is $34$ for $K=36$. For a
vertex $u$ of the other half let $g(u)\ge1$ be the number of points of $T$ that cover it.

\begin{lemma}\label{lem:degree}
Let $T$ be a side with $36$ points. Then some point of $T$ is linked to at least four points of $T$, and $g(u)\ge3$ for some $u$.
\end{lemma}
\begin{proof}
Let $p$ be the number of linked pairs. Each of them has two common neighbours, so $\sum g(u)^2=\sum g(u)+4p=360+4p$.
Let $B$ be the $256\times256$ adjacency matrix between the halves. The eigenvalues of $\FQ_{10}$ are $10-4j$ with $0\le j\le5$, so those of $B^{\mathsf T}B$ are $100$, $36$ and $4$, and $100$ belongs only to the
constant vectors. Splitting the characteristic vector of $T$ into its constant part and the rest gives
\[
  \sum g(u)^2\ \ge\ 100\cdot\frac{36^2}{256}+4\Bigl(36-\frac{36^2}{256}\Bigr)=630 .
\]
So $4p\ge270$, hence $p\ge68$, and the average number of points linked to a point of $T$ is at least $136/36>3$.
If $g\le2$ everywhere, then $\sum g(u)=360$ means that $104$ vertices have $g=2$ and $152$ have $g=1$, so $\sum g(u)^2=568<630$.
\end{proof}

\subsection*{The classification}
The points linked to $0$ are the $45$ sums $g_a+g_b$, so a set of such points is a graph on the vertex set $\{1,\dots,10\}$. For a point $x$ of a side $T$, the
points of $T$ linked to $x$ form, after translation by $x$, a graph $H_x$. Fix an isomorphism invariant $\varphi$ of such graphs with
values in an ordered set. After a translation we may assume that $0\in T$, that $H_0$ has the largest number $D$ of edges among all $H_x$, and that $\varphi(H_0)$ is largest among the
$H_x$ with $D$ edges. After a permutation of the $g_i$ we may assume that $H_0$ is the chosen representative of its isomorphism class. By Lemma~\ref{lem:degree} we have $D\ge4$, and
by monotonicity the set consisting of $0$ and the points in $H_0$ has loss at most $34$. There are $206{,}796$ such graphs. They are generated by adding one edge at
a time, which cannot decrease the loss.

For each of these graphs $H$ we search for all sides with $36$ points for which $H_0=H$, $H_x$ has at most $D$ edges for all $x$, and $\varphi(H_x)\le\varphi(H)$ if
$H_x$ has $D$ edges. The search branches on the points that cover a given vertex, as in Section~\ref{sec:nine}, and uses~\eqref{eq:bound} and the condition $p\ge68$ from the proof of Lemma~\ref{lem:degree}. It stops as soon as the chosen
points form a side, possibly with fewer than $36$ points. So for every side $T$ with $36$ points the output contains a side that is equivalent to a subset of $T$.

Symmetry is used in one more way. At each node let $X$ be the set of all solutions that satisfy the conditions imposed so far, and let $\Gamma$ be a group
of permutations of the $g_i$ that maps $X$ to itself. At the root $\Gamma$ is the automorphism group of $H$; the conditions above are invariant under it. Conclusions drawn
from~\eqref{eq:bound} or from the degrees hold for all of $X$ and do not change $X$. After the branch for a point $v$ has been searched, the whole orbit $\Gamma v$ is excluded. This is allowed: if
$T\in X$ contains $\gamma v$, then $\gamma^{-1}T\in X$ contains $v$ and was found. The remaining set of solutions is again
invariant under $\Gamma$. In the branch for $v$ the group is replaced by the stabilizer of $v$.

\begin{computation}\label{comp:36}
There are four cores $C_0,\dots,C_3$, ten sides $E_1,\dots,E_{10}$ with $35$ points, and $7{,}481$ sides with $36$ points, all listed in the data, such that every side $T$ with $36$ points satisfies one
of the following.
\begin{enumerate}
\item[(1)] $T$ contains a core equivalent to one of $C_0,\dots,C_3$.
\item[(2)] $T$ contains a side equivalent to one of $E_1,\dots,E_{10}$.
\item[(3)] $T$ is equivalent to one of the $7{,}481$ listed sides, which contain no core.
\end{enumerate}
The $E_i$ contain no core.
\end{computation}

We call the $E_i$ and the sets equivalent to them \emph{exceptional}. The cases overlap; for instance $1{,}938$ of the $7{,}481$ sides contain an exceptional side. The cores and the exceptional sides are printed in
the appendix. Each of the four cores covers $224$ vertices once and $32$ vertices three times. They have
$28{,}800$, $1{,}209{,}600$, $604{,}800$ and $691{,}200$ images in one half. We do not claim that every core is equivalent to one of these four. What was checked is that no other core occurs in the output.

The search took $8.1$ CPU hours and $3.6\cdot10^8$ nodes. The list was then produced a second time by other programs. These start from a vertex $u$ for which $m=g(u)$ is largest.
By Lemma~\ref{lem:degree} $m\ge3$, and $m\le9$, since $m$ points with a common neighbour have loss $(m-1)(m-2)/2$, which is $36$ for $m=10$. For each $m$ there is, up to
equivalence, one starting set. For $4\le m\le9$ this search was completed ($1.9$ CPU hours, $3.1\cdot10^8$ nodes). For $m=3$ it was stopped after $27{,}620$ of $39{,}768$ parts, without a solution. The case $m=3$ was
completed with a third program, which starts from a point with the most linked points, as above, and uses in addition that $g\le3$; there is no solution.
The sides without a core in this second output form again $7{,}481$ classes with $36$ and ten classes with $35$ points, and the representatives are equivalent, one by one, to those of the first list.

\subsection*{Smaller sides}
\begin{proposition}[computer-assisted]\label{prop:35}
Let $A$ be a side with $35$ points. Then $A$ contains a core equivalent to one of $C_0,\dots,C_3$, or $A$ is exceptional.
\end{proposition}
\begin{proof}
Choose a point $x\notin A$ linked to $A$. Then $T=A\cup\{x\}$ is a side with $36$ points, and Computation~\ref{comp:36} applies.

If $T$ is one of the $7{,}481$ sides, then $A$ arises from it by deleting a point. A program finds $1{,}948$ sides of this form, and all are exceptional.

If $T$ contains an exceptional side $E$, then $A=E$, or $A$ arises from $E$ by replacing one point. For the ten representatives there are $20$ sides of the
second form. Ten of them contain a core equivalent to one of the $C_i$, and the other ten are exceptional.

Let $T$ contain a core $C$ equivalent to some $C_i$. If $x\notin C$, then $C\subseteq A$. Otherwise $A=(C\setminus\{x\})\cup F$ with $|F|=4$. In each $C_i$ every
point $x$ is the only one that covers a certain set of seven vertices. These are neighbours of $x$, so any other point covers at most two of them, and $F$ has to cover all seven. This leaves few
possibilities for $F$. A program goes through them for all $x\in C_i$ and $i=0,\dots,3$. It finds $9{,}216$ sides, and all are exceptional.
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:34}
There is no side with at most $34$ points.
\end{proposition}
\begin{proof}
Otherwise there is a side $A$ with exactly $34$ points. Let $x\notin A$ be linked to $A$, and apply Proposition~\ref{prop:35} to $T=A\cup\{x\}$.

Deleting a point of $E_1,\dots,E_{10}$ never leaves a side (program), so $T$ is not exceptional, and $T$ contains a core $C$ equivalent to some $C_i$. If $x\in C$, then
$A=(C\setminus\{x\})\cup F$ with $|F|=3$, but three points cover at most six of the seven vertices covered only by $x$ in $C$. If $x\notin C$, then $A$ consists of $C$ and two more points. The graph of linked pairs of each $C_i$ has eight components, and a
program finds that it still has at least two components after any two points are added. So $A$ is not linked.
\end{proof}

The computations in these two proofs take about a minute together. Propositions~\ref{prop:35} and~\ref{prop:34} were first found by direct searches: there are $1{,}830$ classes of sides with $35$ points, of
which ten are exceptional, and no side with $34$ points. These searches are not needed for the proof.

\section{The folded $10$-cube: joining two sides}\label{sec:join}

\begin{proposition}[computer-assisted]\label{prop:71}
$\FQ_{10}$ has no connected dominating set with $71$ vertices.
\end{proposition}

Suppose that $S$ is one. By Lemma~\ref{lem:halves} and Proposition~\ref{prop:34} its parts in the two halves are sides with $35$ and $36$ points. Exchanging the halves if
necessary, let $A$ be the part with $35$ and $B$ the part with $36$ points. Proposition~\ref{prop:35} gives two possibilities for $A$ and Computation~\ref{comp:36} gives three for $B$. Conversely, the union of two
sides in different halves dominates, so the only question is whether it can be connected. The six cases are in Table~\ref{tab:join}.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
$A$ ($35$ points) & $B$ ($36$ points) & what is searched\\
\midrule
core $+\,3$ & core $+\,4$ & $6{,}175$ positions of two cores, $3$ and $4$ free points, both ways\\
core $+\,3$ & exceptional $+\,1$ & all images of the cores $\times$ $10$ sides, $3$ and $1$ free points\\
core $+\,3$ & one of $7{,}481$ & all images of the cores $\times$ $7{,}481$ sides, $3$ free points\\
exceptional & core $+\,4$ & all images of the cores $\times$ $10$ sides, $4$ free points\\
exceptional & exceptional $+\,1$ & $10\times10$ ordered pairs, all relative positions, $1$ free point\\
exceptional & one of $7{,}481$ & $74{,}810$ pairs, all relative positions\\
\bottomrule
\end{tabular}
\medskip
\caption{The six cases. ``Core'' means a core equivalent to one of $C_0,\dots,C_3$. The four cores have $2{,}534{,}400$ images in one half. No case contains a connected set.}\label{tab:join}
\end{table}

\subsection*{Cases with a core}
Here a set $S_0\subseteq S$ is given: the union of two cores, or of a core and a listed side. We have to decide whether $S_0$ becomes connected when at most a given number of free points is added in each half. Let $S_0$ have
$c$ components. For a free point $v$ let $d(v)$ be the number of components of $S_0$ that contain a neighbour of $v$. Suppose that adding $v_1,\dots,v_k$, $k\ge1$, gives a connected graph. Contract the components of $S_0$. A spanning tree of the resulting
graph has $c+k-1$ edges, at most $k-1$ of them join two of the $v_i$, and there are no edges between components. So $c\le d(v_1)+\dots+d(v_k)$. This is used as a bound. If $c>1$, some $v_i$ has a neighbour in any given
component; the search branches on these points for a component with few candidates, and excludes a point that was tried.

One further test is used. If a set with parts $A$ and $B$ is connected, it has at least $|A|+|B|-1$ edges. Counting the edges at the points of $A$ gives
\begin{equation}\label{eq:edges}
  \sum_{a\in A}\bigl(g_B(a)-1\bigr)\ \ge\ |B|-1 ,
\end{equation}
where $g_B(a)$ is the number of neighbours of $a$ in $B$. Let $X\subseteq B$ and $Y\subseteq A$ be the given sets, let $k_B$ and $k_A$ be the numbers of free points, and let $M_X$
and $M_Y$ be the largest number of points of $X$ and of $Y$, respectively, that cover one vertex. A free point of $A$ contributes at most $M_X+k_B-1$ to the sum in~\eqref{eq:edges}, and a free point of $B$ raises the
terms of the points of $Y$ by at most $M_Y$ in total. So a position is discarded unless
\[
  \sum_{y\in Y}\bigl(g_X(y)-1\bigr)\ \ge\ |X|+k_B-1-k_A(M_X+k_B-1)-k_BM_Y .
\]
The roles of the two halves may be exchanged here.

For two cores one may fix the first as $C_i$ and take the images of $C_j$ up to the symmetries of $C_i$. Since a translation exchanges the halves, $i\ge j$ suffices if the free points are distributed in both
ways. This gives $29+98+84+35+1948+1026+1002+795+534+624=6175$ positions.

\subsection*{Cases without a core}
Let $B_0$ be an exceptional side and $A_0$ the other given side; in both cases $B_0$ is the part that is called $A$ in Table~\ref{tab:join}, so the two letters are exchanged here. One has to
consider all $2^8\cdot10!$ positions of $A_0$ relative to $B_0$. They are searched by choosing the images of the $g_i$ one after the other. Two points of $B_0$ can be joined
only through points of the other half that are covered by $B_0$ at least twice. For each of the ten exceptional sides there are exactly $61$ such points, and a partial choice determines for some of them whether they
belong to the image of $A_0$. A branch is discarded if the remaining ones cannot satisfy~\eqref{eq:edges}, or do not suffice to connect $B_0$. With one free point, which is added to $A_0$, the largest gain
that the point can make in~\eqref{eq:edges} is taken into account.

The search starts as follows. Fix $b_0\in B_0$. If the union is connected, some neighbour of $b_0$ that is covered by $B_0$ at least twice lies in the image of $A_0$. The search tries all such neighbours and all points
of $A_0$ that can be mapped there. If a free point is allowed, it could be this neighbour. Then the search is done for two points $b_0$ of $B_0$ that are not linked. They have no common neighbour, so
for at least one of them the free point is not needed.

\begin{computation}\label{comp:join}
None of the six cases in Table~\ref{tab:join} contains a connected set.
\end{computation}

This proves Proposition~\ref{prop:71}, and with it $a(10)\ge72$. The search of all cases was repeated with two other programs, which work in the coordinates of $\FQ_{10}$ itself. For the cases with a core the second program grows one component point by point. For
the cases without a core it also chooses the images of the $g_i$ one after the other and uses~\eqref{eq:edges}, but it was written separately. No connected set was found. These programs also confirm that sides with $35$ and $35$ points do not form a connected set, which follows from Proposition~\ref{prop:71} by adding a point.

The set
\begin{quote}\small\ttfamily\raggedright
006 018 01c 021 025 02a 031 03c 042 058 05c 061 065 06e 075 078 081 082 083 086 089 08d 091 092 0a1 0b7 0bb 0bf 0c2 0c6 0c9 0cd 0d6 0f3 0fb 0ff 103 10b 10f 118 11f 123 125 132 136 147 14b 14f 15b 15c 161 172 176 191 194 195 1a0 1a1 1a3 1a8 1ab 1ac 1ae 1bb 1d0 1d1 1d5 1e4 1e8 1ea 1ec 1ff
\end{quote}
is connected, dominates $\FQ_{10}$ and has $72$ vertices, $36$ in each half. The vertices are the numbers $0,\dots,511$ in hexadecimal notation, read as vectors in $\F_2^9$, and the $g_i$ are $1,2,4,\dots,256$ and
$511$. This completes the proof of Theorem~\ref{thm:main}. \qed

\begin{remark}
We have $40$ connected dominating sets with $72$ vertices, found by a heuristic search. In each of them both parts consist of a core equivalent to one of $C_0,\dots,C_3$ and four more points. We do not know whether all sets
of this size have this form.
\end{remark}

\section{Checks and limits}\label{sec:trust}

\subsection*{Checks}
The programs for the searches were compared with known numbers and with known solutions.
\begin{itemize}
\item The number of minimum connected dominating sets of $\FQ_n$ is A382299 in the OEIS. The program of Section~\ref{sec:nine} gives $40$, $1{,}520$, $4{,}256{,}000$ and $6{,}485{,}283{,}840$ for $n=5,6,7,8$, which agrees.
\item For $200$ connected dominating sets of $\FQ_9$ with $40$ vertices (images of $50$ sets), the starting window was on the list and no step of the search discarded the set.
\item The number of windows was confirmed by a count that uses no canonical forms and by a separate enumeration with the program nauty~\cite{nauty}.
\item For $n=8$ the programs for sides agree with simple exhaustive programs: there are $1{,}720{,}320$ sides with $11$ points.
\item The program for joining two sides without free points recovers all $40$ known sets with $72$ vertices after their two parts have been moved independently. The version with one free point was tested on
ten examples in which one vertex had been removed. The programs for cores agree with exhaustive search on
several hundred small instances.
\item The logs of the completed searches were checked: every starting set occurs, and no part is missing.
\end{itemize}

\subsection*{Limits}
There is no formal proof. Both programs for $n=9$, and all programs that enumerate sides, use the bound of Lemma~\ref{lem:weight}. The two enumerations of sides
with $36$ points are different in kind only for $m\ge4$; in the case $m=3$ both complete searches start from a point with the most linked points. All long computations were run on similar processors with the same compiler. From the output of the
enumeration we kept the sets without a core; for the sets that contain a core we kept only their number and the type of the core.

\subsection*{Data}
The programs, the lists, the sets with $40$ and $72$ vertices and the logs are at
\begin{center}\url{https://github.com/rmorita-research/folded-cube-exact-values}.\end{center}
The long searches need a processor with AVX-512. The check of the two sets that give the upper bounds, the computations for Propositions~\ref{prop:35} and~\ref{prop:34}, and the first, second and fourth case of Table~\ref{tab:join} can be rerun in a few minutes.

\section*{Use of AI}
The arguments, the programs, the computations and the text of this paper were produced by AI models (Claude Opus~5.6 and Claude Fable~5.2, running in Claude Code) at the request of the author. The author chose the topic and decided
on the approach, and has not checked that the proofs and the programs are correct. No human has checked them. The repeated computations described above were made by separate sessions of the same two models, which
reviewed the work and wrote their own programs. In particular, the derivation of Propositions~\ref{prop:35} and~\ref{prop:34} from Computation~\ref{comp:36} comes from such a review.
In the search for related work a third model, Claude Sonnet~5.6, collected candidate references, which were then read and assessed by Claude Opus~5.6.

\appendix
\section{The cores and the exceptional sides}

The points are vectors in $\F_2^8$, written as hexadecimal numbers, in the coordinates of Section~\ref{sec:halves}.

\medskip\noindent The cores $C_0,\dots,C_3$:
{\footnotesize\ttfamily\begin{flushleft}
06 0b 15 18 21 2c 32 3f 40 4d 53 5e 67 6a 74 79 80 8d 93 9e a7 aa b4 b9 c6 cb d5 d8 e1 ec f2 ff\\[2pt]
00 01 02 03 1c 1e 39 3b 5c 5e 64 65 66 67 79 7b 95 97 a8 aa ac ae b5 b7 c9 cb cd cf d0 d2 f0 f2\\[2pt]
00 01 02 03 1c 1e 3c 3e 59 5b 64 65 66 67 79 7b 95 97 a8 a9 aa ab b5 b7 cc cd ce cf d0 d2 f0 f2\\[2pt]
00 01 02 03 2d 2e 38 3b 54 57 59 5a 6c 6f 75 76 95 96 9c 9f a4 a7 b9 ba c8 cb cd ce e1 e2 f0 f3
\end{flushleft}}
\noindent The exceptional sides $E_1,\dots,E_{10}$:
{\footnotesize\ttfamily\begin{flushleft}
00 01 07 19 1e 25 2b 32 3c 4b 4c 52 55 66 68 71 7f 8a 8d 93 94 a0 ae b7 b9 c4 c6 d1 d8 df e3 e9 ed f4 fa\\[2pt]
00 02 08 0a 19 27 2d 35 3f 54 57 5e 61 6b 6d 72 78 85 8f 93 99 a2 b0 b6 ba bc c6 cc d1 d5 db e3 e4 e9 ee\\[2pt]
00 07 09 0e 14 21 26 2f 3c 46 51 58 5f 6a 70 72 77 79 81 92 9a 9d a9 b2 b5 ba c3 c4 cb cc d7 e3 e4 ec ff\\[2pt]
00 07 0a 0d 25 2f 32 38 3c 53 54 59 5e 61 66 6c 71 7b 88 95 96 9f a3 a9 b0 ba c1 c2 c8 cb dc e4 ee f7 fd\\[2pt]
00 08 0d 1d 1f 26 2e 31 33 4b 51 52 56 65 6b 78 7c 80 88 9d 9f a6 ae b1 b3 bb c5 c7 cb d2 d6 e5 eb f8 fc\\[2pt]
00 09 0e 12 15 27 32 3b 3c 43 46 58 5f 61 6a 6d 74 81 86 88 8c 9d af b3 b4 ba ce d0 d1 d7 db e2 e5 e9 fc\\[2pt]
00 0b 12 1e 25 26 27 38 39 40 4d 53 57 5d 6a 6e 73 74 80 8b 96 9e a5 a7 b8 b9 c0 cd d3 dd ea eb ee f3 f4\\[2pt]
00 0c 15 1b 1c 24 28 33 3d 46 49 4f 52 53 67 6e 70 7b 87 8a 92 9d a2 af b5 ba c1 c9 d4 d8 de e1 e9 f6 fc\\[2pt]
00 0e 11 1b 1f 23 2d 32 3c 45 49 56 58 64 6a 77 79 81 8f 90 9e a2 ac b3 bc bd c4 ca cf d7 d9 e5 eb f6 f8\\[2pt]
00 12 19 1f 26 2b 2d 32 34 47 4a 4c 55 57 61 78 7e 82 84 90 9b 9d a4 a9 af b6 c5 c8 ce d7 e3 f1 f3 fa fc
\end{flushleft}}

\end{document}